\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{researchdesk}
\newcommand{\RDTableHead}{\rowcolor{RDTable}}
\usepackage[unicode]{hyperref}
\title{The classical value of three parallel copies\\of the Mermin--Peres magic square game}
\author{Kenny Choi}
\date{2 January 2027}
\RDKind{Preprint}
\RDVersion{v1.1}
\RDShortTitle{Three parallel magic squares}
\RDBylineNote{Independent researcher}
\hypersetup{pdftitle={The classical value of three parallel copies of the Mermin–Peres magic square game},
 pdfauthor={Kenny Choi},pdfsubject={Preprint v1.1. The classical value in Lean 4 and a computer-assisted classification of optimal strategies}}
\newcommand{\D}{\{0,1,2\}}
\newcommand{\w}[1]{\mathrm{#1}}
\newcommand{\xor}{\mathbin{\oplus}}
\newcommand{\comp}[1]{\overline{#1}}
\newcommand{\hd}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\file}[1]{\texttt{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\begin{document}
\maketitle
\begin{abstract}
Playing three magic square games separately wins at most 512 of the 729 equally likely question pairs. By making losses coincide in two games, a known strategy wins 528. We prove that 528 is optimal even when each player uses all three local questions to answer every game. A bound on two games restricted to rectangles reduces the problem to partitions of nine points. We give a Lean~4 proof of the value. A separate computer-assisted argument classifies the optimal deterministic strategies into 513 classes under game relabelings and player exchange. The classification has not been formalized.
\end{abstract}

\section{Can coupling all three games help?}

Alice receives a row number and Bob a column number of a three-by-three square. Alice fills her row with three bits of even parity, and Bob fills his column with three bits of odd parity. They win if the bits at the intersection agree \cite[Sec.~5.1]{bbt}. The players may agree on a strategy in advance but cannot communicate during play. We consider classical strategies throughout.

Play three copies at once. Put $D=\D$. Alice sees $x\in D^3$ and Bob sees $y\in D^3$, independently and uniformly distributed. In copy $i\in D$ the players return words $A_i(x)$ and $B_i(y)$ of the prescribed parities. Each word may depend on the entire local triple. They must win \emph{all three} comparisons. For a deterministic pair of tables write
\[
 W(A,B)=\#\{(x,y)\in D^3\times D^3:\ A_i(x)_{y_i}=B_i(y)_{x_i}\text{ for every }i\in D\}.
\]

In one square, perfect agreement would give a single array with even total parity by rows and odd total parity by columns. One disagreement suffices, so playing independently gives $8^3=512$ wins. Ara\'ujo, Hirsch and Quintino \cite[Sec.~4.1, p.~9]{ahq} obtained the two-copy maximum of 66 and the lower bound $66\cdot8$ for three copies. The question is whether dependence across all three can save another loss.

\begin{theorem}[Classical value]\label{thm:value}
The maximum of $W$ over deterministic tables is $528$. The optimal probability of winning all three copies, allowing private and shared randomness independent of the questions, is $528/729=176/243$.
\end{theorem}

Call a copy \emph{constant for a player} if that answer depends only on the label in that copy. The word may vary with that label. A local relabeling permutes the questions on each side and, at each local question, permutes the legal answer triples. It must preserve winning and losing for every question pair and every pair of legal answers. We also consider exchanging the two players globally, complementing every bit to restore the required parities.

\begin{theorem}[Optimal deterministic strategies]\label{thm:count}
Exactly $230{,}147{,}702{,}784$ ordered pairs of labeled tables attain 528. For each player, one or two copies are constant. The pairs form $1{,}024$ classes under local relabelings with roles fixed, and $513$ classes when global exchange is allowed.
\end{theorem}

\newpage
\subsection{Where the extra wins come from}
Write $e_j$ for the word with a single one at position $j$ and $\comp{e_j}$ for its bitwise complement. All indices start at zero. For copy $i$, use the following entries whenever the corresponding label is zero.

\begin{RDTable}
\begin{tabular}{cll}
\RDTableHead
Copy & Alice, if $x_i=0$ & Bob, if $y_i=0$\\
\hline
$0$ & $\comp{e_{x_1}}$ & $e_0$\\
$1$ & $\comp{e_0}$ & $e_{y_0}$\\
$2$ & $\comp{e_0}$ & $e_0$\\
\hline
\end{tabular}
\end{RDTable}
For $x_i\ne0$ Alice gives $\w{000}$, and for $y_i\ne0$ Bob gives $e_0$. On the board of the first two games, the losses in copies 0 and 1 are respectively
\[
 \{x_0=0,\ y_0=x_1\},\qquad \{y_1=0,\ x_1=y_0\}.
\]
Each set contains nine pairs. Their intersection contains three, one for each value of $x_1=y_0$. This leaves $81-(9+9-3)=66$ wins. The last game fails just at $x_2=y_2=0$, giving 528 wins overall.

Only one of the 513 classes has a copy constant for both players (Section~\ref{sec:orbits}). The construction above belongs to it. In each of the other 512 classes, every copy depends on another question for at least one player.

\subsection{Why a search is possible}
A player has $64^{27}$ tables. To see which of these can be competitive, fix one copy and a cell of its square. The two other labels on each side still range over nine possibilities. On the pairs where the chosen bits agree, we have to win two more games. The agreement set splits into two rectangles, one for each agreed bit. Parity forces losses even inside these rectangles.

Summing the resulting cell bounds gives a restriction on \emph{how} Alice can use her other labels. At a hypothetical score above 528, two rows in each copy must have fixed words. After a change of labels and bits, the only choice left is the location of one zero in the third row. Its position partitions the nine contexts into three parts. Sections~\ref{sec:rect}--\ref{sec:search} prove this reduction and optimize Bob's responses without restricting them.

At the threshold of 528, extra cases survive the cell bounds. An entire cell can force an optimal two-game response, and that response is unique. Following the resulting constraints from cell to cell rules out the extra cases. Sections~\ref{sec:optimal}--\ref{sec:orbits} then count all ties and determine the full symmetry group.

\subsection{Related results}
M\'arton et al.\ \cite[preprint, Table III, local column]{mbdv} mark 528 as heuristic. The rigidity result of Coudron and Natarajan \cite{cn} concerns nearly perfect entangled play up to local isometries. Our equivalence concerns deterministic play under symmetries of the game.

Both theorems appeared with computational proofs in the earlier version \cite[Theorems 1 and 2]{old}. Section~\ref{sec:lean} adds the Lean proof of Theorem~\ref{thm:value}. A later four-copy argument also gives the three-copy upper bound by taking $t=0$ in \cite[Lemma 2, pp.~8--10]{four}. Pairing is optimal at four copies \cite[Theorem 1]{four}, but for every $n\ge179$ the maximum exceeds $66^{n/2}$ \cite[Theorem 1]{beyond}. Neither later result is used below.

\newpage
\section{What can two games win on a rectangle?}\label{sec:rect}

Fix one of the three copies and its two question labels. Call the pair of remaining labels on either side a \emph{context} in $Q=D^2$. Let $X,Y\subseteq Q$ be the contexts in which Alice and Bob, respectively, put a one at the chosen intersection. They agree exactly on
\[
 (X\times Y)\ \cup\ (\comp X\times\comp Y),
\]
where complements are in $Q$. On each rectangle their remaining answers form a legal two-copy strategy. We need a loss bound that works even for highly uneven rectangles.

\subsection{Sampling one question of each kind}
Take arbitrary $S,T\subseteq Q$. Choose one of the two games. Group the questions of $S$ by their label in that game, and do the same for $T$. Write $r_i,s_j$ for the group sizes. If every size is positive, put
\begin{equation}\label{eq:L}
 L_0=\#\{(i,j):r_i s_j=9\}+\min\{6,\min_{i,j} r_i s_j\}.
\end{equation}
If any size vanishes put $L_0=0$. Let $L(S,T)$ be the larger of the two values, one for each choice of game.

\begin{lemma}\label{lem:rect}
Every two-copy strategy loses on at least $L(S,T)$ pairs in $S\times T$.
\end{lemma}
\begin{proof}
Suppose all groups are nonempty. Let $e_{ij}$ count disagreements in the chosen game in the block formed by groups $i,j$. Sample one question independently and uniformly in each of the six groups. The nine comparisons between the samples form a single magic square game. At least one fails by parity. Taking expectations gives
\begin{equation}\label{eq:trans}
 \sum_{i,j}\frac{e_{ij}}{r_i s_j}\ge 1.
\end{equation}

In a block of size nine, the other game runs through a full square and forces at least one loss. The chosen game compares two strings of three bits on their Cartesian product. If the strings contain $a,b$ ones, then $e_{ij}=a(3-b)+(3-a)b$, either zero or at least three. Thus the number of pairs lost in the block is at least
\[
 \max(1,e_{ij})\ \ge\ 1+\tfrac23 e_{ij}.
\]
In a smaller block use just $e_{ij}$. After reserving one loss in each full block, the coefficient of $e_{ij}/(r_i s_j)$ is six in full blocks and $r_i s_j$ elsewhere. The least of these coefficients and \eqref{eq:trans} give \eqref{eq:L}. A missing group gives the trivial bound by definition.
\end{proof}

\subsection{From rectangles to cells}
Subtract the forced losses on both rectangles. The resulting bound on wins in a cell and its relaxation at fixed support sizes are
\begin{align}
 H(X,Y)&=|X||Y|+|\comp X||\comp Y|-L(X,Y)-L(\comp X,\comp Y),\label{eq:H}\\
 G(u,v)&=\max_{|X|=u,\ |Y|=v} H(X,Y).\label{eq:G}
\end{align}
For example, two sets of size eight have group sizes $3,3,2$ up to order in either game. Four blocks are full and the smallest has size four. The complementary singleton sets give no forced loss. Thus $G(8,8)=64+1-8=57$. On the full two-game board $L(Q,Q)=15$, giving the upper bound of 66 used below.

\newpage
\section{Which rows can depend on the other questions?}\label{sec:weights}

For a fixed copy, let $u_{ij},v_{ij}$ be the support sizes at cell $(i,j)$ and write $U=(u_{ij})$, $V=(v_{ij})$. Each row of $U$ counts ones in nine even words, and each column of $V$ counts ones in nine odd words. The nine cells partition the question pairs, so
\begin{equation}\label{eq:B}
 W(A,B)\le S(U,V):=\sum_{i,j\in D}G(u_{ij},v_{ij}).
\end{equation}
This holds separately for each copy. Computing \eqref{eq:G} over the $512^2$ pairs of subsets of $Q$ gives the table below. Complementing both supports preserves agreement, so $G(u,v)=G(9-u,9-v)$. Interchanging the players also preserves the bound.

\begin{RDTable}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{c|rrrrrrrrrr}
\RDTableHead
$u\backslash v$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9\\
\hline
0 &66&60&54&48&42&36&27&18&9&0\\
1 &60&57&52&47&42&37&30&23&16&9\\
2 &54&52&49&46&42&38&33&28&23&18\\
3 &48&47&46&45&42&39&36&33&30&27\\
4 &42&42&42&42&41&40&39&38&37&36\\
\hline
\end{tabular}
\end{RDTable}

\subsection{Two cells can compete for the same contexts}
The sum in \eqref{eq:B} allows each cell to use its own best supports. In a common column, however, all three of Bob's bits come from the same nine words.

\begin{lemma}\label{lem:cap}
Suppose two cells in a column have Alice supports of size eight and complementary Bob supports $T,\comp T$ of sizes four and five. Together they contribute at most 77 wins, although their separate bounds sum to 79. The conclusion also holds with the roles reversed.
\end{lemma}
\begin{proof}
The agreement areas are $8\cdot4+5=37$ and $8\cdot5+4=44$. Any five-point subset of $Q$ meets all labels in at least one grouping, since missing a row and a column leaves only four points. Against eight points, \eqref{eq:L} then forces at least two losses. If $T$ also meets all labels in some grouping, we get $35+42$.

Otherwise $T$ fills a two-by-two square. Its complement has group sizes $3,1,1$ in both groupings. Against sizes $3,3,2$ this gives two full blocks and minimum size two. We get $37+40$. The separate bounds are $G(8,4)=37$ and $G(8,5)=42$.
\end{proof}

\subsection{The row condition}
We seek two rows on which Alice always plays fixed words $a,b$, with the remaining row never playing $a\xor b$ (bitwise XOR). Call this the \emph{row condition}. It permits us to clear the two fixed rows while keeping a nonzero word in the third. Bob's \emph{column condition} is the same test after exchanging players and complementing all bits.

These tests use counts alone. There are $\binom{12}{3}=220$ multisets of nine even words. For a count triple $(u,v,w)$, the multiplicity of $\w{110}$ is $(u+v-w)/2$. Permuting positions gives the other two weight-two multiplicities, and subtraction from nine gives that of $\w{000}$. Thus all 220 count triples are distinct. Complementation gives the analogous list for odd words.

\newpage
\section{From unrestricted tables to three partitions}\label{sec:search}

\subsection{Filtering without losing a candidate}
For a column $u$ of $U$, write $C(u,v)=\sum_i G(u_i,v_i)$ and $M(u)=\max_v C(u,v)$ over all 220 possible Bob columns. Enumerate all $220^3=10{,}648{,}000$ ordered Alice matrices. For threshold $t$, skip a matrix only if $s=\sum_j M(u_{*j})<t$. In column $j$ retain every $v$ satisfying
\begin{equation}\label{eq:trim}
 C(u_{*j},v)+s-M(u_{*j})\ge t .
\end{equation}
Even the best other columns cannot rescue a discarded choice. Take the product of the three retained lists and check $S(U,V)\ge t$ explicitly.

\hd{Finite check 1}
At $t=529$, \file{reduction.py} retains 36,528 ordered pairs. Both conditions hold for 34,224. Each of the other 2,304 has $S=529$ and admits Lemma~\ref{lem:cap}, so its score is at most 527.

Here is the test for the lemma. Try every ordered pair of distinct positions in each column where both Alice counts are 1 or 8. At a count of 1 recode both compared bits by complementation, preserving agreement. Require the recoded Bob counts to be 4 and 5, in order, and the recoded bits to be different on every word of positive multiplicity in that column. This guarantees complementary supports for any assignment of words to contexts. Also try the exchanged orientation $(9-V^{\mathsf T},9-U^{\mathsf T})$, with subtraction entrywise.

\subsection{Normalizing Alice}
A score of at least 529 now forces the row condition in every copy. In one copy move the fixed rows to labels 1 and 2. Add the binary matrix with rows $(a\xor b,a,b)$ to both players' words modulo two, using the requested row for Alice and the requested column for Bob. This \emph{shift} preserves all six parities and changes both compared bits equally. Alice plays zero off row 0. On row 0 she plays a nonzero even word, which has a single zero.

Make the row permutations in all copies before shifting. A label change acts on the whole question tuple and on the corresponding answer positions of the opponent. It merely permutes the contexts of the other rows. Thus we obtain three maps $f_i:Q\to D$ specifying the zero positions. A column permutation in copy $i$ permutes the fibers of $f_i$ without changing Alice's other maps. Bob is still unrestricted.

\subsection{Encoding the maps}
Use bit $a+3b$ of a nine-bit mask for context $(a,b)$, taking the remaining copy indices in increasing order. Each map gives a partition into three fibers. Sort their masks numerically and retain empty parts with multiplicity. With one, two or three nonempty parts the total number is
\[
 1+\frac{2^9-2}{2}+\frac{3^9-3\cdot 2^9+3}{6}=3{,}281.
\]
Indeed, the last two numerators count onto maps to two and three labels. Equivalently, enumerate all $3^9$ maps and keep just the sorted triples. Repeated empty masks correspond to distinct questions even when they describe the same empty set.

\newpage
\subsection{The best reply at a fixed question}
Fix Bob's question $y$. Let $m_i$ be the fiber for column $y_i$ in copy $i$. In the normalized table Alice's bit at this intersection is one precisely when $x_i=0$ and $x_{-i}\notin m_i$, where $x_{-i}$ omits coordinate $i$. In particular, the three masks determine all three compared bits for each $x$.

For each of Bob's $4^3=64$ legal answers, intersect the three sets of Alice questions on which the individual bits agree. Let $F(m_0,m_1,m_2)$ be the largest intersection size. Bob can choose an answer attaining this maximum separately for every $y$. Conversely Bob must give the same answer at $y$ whatever Alice was asked. Thus his exact best score against partitions $P_0,P_1,P_2$ is
\begin{equation}\label{eq:F}
 \sum_{a\in P_0}\sum_{b\in P_1}\sum_{c\in P_2}F(a,b,c).
\end{equation}

\hd{Finite check 2}
The program \file{search.cpp} stores an agreement set in 27 bits and tabulates all $512^3$ entries of $F$. For each ordered pair $P_0,P_1$, sum the first two indices of \eqref{eq:F} for each possible third mask. Evaluating any $P_2$ then takes three table entries. The program examines all $3{,}281^3=35{,}319{,}837{,}041$ triples. The maximum is 528, attained by 20,745 triples.

\begin{proof}[Conclusion of Theorem~\ref{thm:value}]
Any deterministic score above 528 would be at least 529. The reduction would give a triple with best score at least as high, contradicting the search. Section~1 attains 528. Fixing all shared and private random choices fixes two deterministic response tables. Since the choices are independent of the questions, the winning probability is an average of deterministic scores divided by 729.
\end{proof}

\subsection{A second way to check the list}
The value proof needs only the maximum. The classification will need the \emph{whole} list at the ceiling. To check it, allow a different third partition for each pair of parts $a,b$ and define
\[
 K(a,b)=\max_T\sum_{c\in T}F(a,b,c).
\]
For fixed $P_0,P_1$ the sum of $K(a,b)$ over their parts bounds \eqref{eq:F} for every common $P_2$. Only 14,857 ordered partition pairs reach 528 under this relaxation.

The program \file{crosscheck.cpp} generates partitions one context at a time and evaluates the third reply as follows. After fixing Bob's first two words, let $z,p,q$ count the surviving Alice questions with $x_2=0,1,2$ respectively. Among the $z$ let $t$ lie in the third mask. The four choices $e_0,e_1,e_2,\w{111}$ then give
\[
 z-t+p+q,\quad t+q,\quad t+p,\quad z-t
\]
wins. Maximizing over the first two words recovers $F$. Trying every third partition for the surviving pairs reproduces all 20,745 triples. This checks the search separately but shares the reduction to partitions.

\newpage
\section{Why equality in a full cell is restrictive}\label{sec:optimal}

To prove Theorem~\ref{thm:count}, we have to justify the same normalization at 528. The count test now admits new pairs $(U,V)$ that violate the row or column condition. For the remaining difficult cases $W=S=528$, so \emph{every} cell must attain its bound in \eqref{eq:G}. If the bits agree constantly in a cell, its other two games must therefore win 66 times. We first show how much this determines.

A player's \emph{local score} at one question is the number of opposing questions won there. Against a fixed opposing table, maximizing the total is equivalent to maximizing every local score.

\begin{lemma}\label{lem:unique}
All pairs scoring 66 on two copies are equivalent under role-preserving relabelings. Given either table of such a pair, the optimal opposing table is unique. Its nine local scores are three sixes and six eights.
\end{lemma}
\begin{proof}
Let $e$ count the disagreements in one copy. Fixing the other two labels in any of nine ways leaves a one-copy game, so $e\ge9$. All blocks in Lemma~\ref{lem:rect} are full. Its proof gives at least $9+2e/3$ losses. With just 15 losses we must have $e=9$ for either choice of copy. Thus every fixing of the other two labels leaves a single disagreement.

Call these other labels $u,v$. The disagreement matrix on the chosen square is the XOR of Alice's row array at $u$ and Bob's column array at $v$. Its unique one has row index depending only on $v$, since the Alice rows have even parity. Its column index depends only on $u$, since the Bob columns all have odd parity. If both indices varied, two choices of $u$ and two of $v$ would give four distinct singleton positions. Yet the XOR of the four matrices vanishes, since each player's array occurs twice. So at least one index is fixed.

The two sets of nine disagreements intersect in $9+9-15=3$ points. If both copies had a fixed row, fixing those rows would determine both columns, leaving just one point. The same holds for two fixed columns. Thus after ordering the copies the two sets have equations
\[
 x_0=a,\ y_0=f(x_1),\qquad y_1=b,\ x_1=g(y_0).
\]
Intersections correspond to $x_1=g(f(x_1))$. All three labels solve this equation, so the maps are inverse permutations. Move $a,b$ to zero and relabel $y_0$ by $f^{-1}$ to recover the two loss sets of Section~1.

Two realizations of the same disagreement arrays differ by shifts. At any fixed intersection, the change to Alice's bit must equal the change to Bob's for every pair of contexts. Since the contexts vary independently, the change is constant there. Legality makes the matrix of changes even in every row and column. This proves the equivalence.

For the example in Section~1, \file{reduction.py --equality} tests the 16 legal replies at each of nine questions on each side. Each maximum is unique, with the stated distribution of local scores. Relabelings preserve the maximizing sets up to bijection, proving the claim for every optimal pair.
\end{proof}

\newpage
\section{Consistency across full cells}\label{sec:joint}

Assume $W=S(U,V)=528$. Join row $i$ and column $j$ in a bipartite graph if $u_{ij}=v_{ij}\in\{0,9\}$. In such a \emph{full cell} the chosen bits always agree and the remaining two games attain $G(0,0)=G(9,9)=66$.

At row $i$, Alice uses the same two-game table against all neighboring columns. Lemma~\ref{lem:unique} therefore forces those columns to use the same two-game table for Bob. Following paths, all columns of a component containing an edge share this table. The bit Bob plays in the chosen copy can still depend on his column and context.

\subsection{Testing a row against a whole component}
Let $J$ be the columns of such a component. Choose \emph{any} target row $s$, possibly outside it. For an occurrence of an Alice word $w$ in row $s$, put
\begin{equation}\label{eq:penalty}
 q_j(w)=\begin{cases}v_{sj}&w_j=1,\\9-v_{sj}&w_j=0,\end{cases}
 \qquad p_d(w)=\sum_{j\in J}\min\{d,q_j(w)\}.
\end{equation}
Indeed, $q_j(w)$ counts the opposing contexts agreeing with $w$ in column $j$ at row $s$. Suppose this occurrence has context $z$. Against Bob's shared table the best local score in the other two games is some $d_z$, independent of $j$. At most $\min\{d_z,q_j(w)\}$ contexts can pass both tests.

Exactly three of the $d_z$ equal six and six equal eight. Starting at eight for all nine occurrences, we must subtract three penalties $p_8(w)-p_6(w)$. List the nine penalties, with multiplicities, as $\delta_1\le\cdots\le\delta_9$. Even the most favorable assignment requires
\begin{equation}\label{eq:joint}
 \sum_{j\in J} G(u_{sj},v_{sj})\ \le\
 \sum_{w\text{ on row }s} p_8(w)-\delta_1-\delta_2-\delta_3 .
\end{equation}
The left side is required because every individual cell bound is attained.

\subsection{Why paths matter}
Consider the following counts, with Alice's labels indexing the rows of both matrices.
\[
 U=\begin{pmatrix}0&0&0\\0&0&0\\5&5&8\end{pmatrix},
 \qquad V=\begin{pmatrix}1&0&0\\0&1&0\\8&8&9\end{pmatrix}.
\]
Rows 0 and 1 have full neighbors $\{1,2\}$ and $\{0,2\}$. Each pair alone allows exactly the required 102 wins at row 2. But column 2 connects them. Across all three columns the four occurrences each of $\w{011}$ and $\w{101}$ have $p_8=17$, and the one $\w{110}$ has $p_8=16$. Each penalty is four. The cells need $42+42+60=144$ wins, whereas \eqref{eq:joint} permits only $152-12=140$.

\hd{Finite check 3}
At $t=528$, \eqref{eq:trim} and the total test retain 72,960 pairs. Both conditions hold for 44,160 and Lemma~\ref{lem:cap} excludes the same 2,304 as before. All remaining 26,496 have $S=528$ and violate \eqref{eq:joint} for some component and target row in one of the two orientations. The check in \file{boundary.py} tries all $\binom93=84$ placements of the three sixes. Using only immediate neighbors would leave 576 pairs unresolved. With paths, the normalization covers every optimum.

\newpage
\section{Counting all labeled pairs}\label{sec:labeled}

\subsection{Every maximizing reply counts}
Each of the 20,745 maximizing triples fixes one normalized Alice table. Bob must maximize at each question. For instance, take Alice's table in the first line of \file{representatives.txt}. Bob has a unique best answer at 26 questions. At $(0,2,2)$ the following five triples each win on 12 Alice questions. This is the local maximum.
\[
\begin{gathered}
 (\w{001},\w{100},\w{001}),\quad(\w{010},\w{100},\w{001}),\quad
 (\w{100},\w{100},\w{001}),\\
 (\w{100},\w{100},\w{010}),\qquad(\w{100},\w{100},\w{100}).
\end{gathered}
\]
Keeping one winner would miss four optimal table pairs for this Alice alone.

\hd{Finite check 4}
For every maximizing triple, \file{classify.cpp} compares each of the 64 replies at each Bob question directly against all 27 Alice questions. It checks that the local maxima sum to 528 and takes the product of all 27 sets of maximizing answers. All 199,542 resulting pairs are distinct. The last column bounds the number of original labeled pairs per normalized pair.

\begin{RDTable}
\begin{tabular}{crrr}
\RDTableHead
Constant copies for Alice & Alice tables & Pairs & Bound per pair\\
\hline
0 & 0 & 0 & ---\\
1 & 19,785 & 29,460 & $48\cdot288^2$\\
2 & 960 & 170,082 & $48^2\cdot288$\\
3 & 0 & 0 & ---\\
\hline
Total & 20,745 & 199,542 &\\
\hline
\end{tabular}
\end{RDTable}

\subsection{Reversing the normalization}
Make the normalization deterministic and record enough information to undo it. In every copy, after moving the rows, save the constant words on rows 1 and 2. These determine the shift, with $4^2=16$ possibilities.

\hd{Nonconstant copy}
The row condition leaves exactly one varying row. Record its label, move it to zero and put the remaining rows in increasing order of their original labels. The three masks are distinct since disjoint nonempty masks differ and at most one is empty. Record the sorting permutation of the columns. This gives at most $3\cdot16\cdot6=288$ records.

\hd{Constant copy}
Keep the row order. The row condition says that the XOR of all three words is nonzero, so clearing rows 1 and 2 leaves a nonzero even word on row 0. Record its zero position. Sort the masks keeping the two empty parts in their original relative order. This gives at most $16\cdot3=48$ records.

Undo all column sorts, then shifts, then row moves, including the induced changes of context in the other copies. The normalized pair and record recover both original tables. The number of labeled optima is therefore at most
\[
 29{,}460\cdot48\cdot288^2+170{,}082\cdot48^2\cdot288=230{,}147{,}702{,}784.
\]
The operations preserve the number of constant copies. The table proves the assertion about Alice in Theorem~\ref{thm:count}, and exchanging players and complementing bits proves it for Bob.

\newpage
\section{Which relabelings preserve the game?}\label{sec:group}

Theorem~\ref{thm:count} allows arbitrary local bijections preserving the win predicate on \emph{all} legal answers. In particular we must justify that relabelings preserve the copy structure. Looking just at the win matrix of one strategy would not suffice.

\subsection{Recovering the directions of the questions}
First keep the roles fixed. Denote the two question permutations by $\alpha,\beta$. At a fixed pair $(x,y)$, give an answer the \emph{color} in $\{0,1\}^3$ consisting of its three selected bits. Every color occurs on each side and winning means equality of colors. Two answers on one side have identical sets of winning opponents precisely when their colors agree. Thus an answer bijection induces a permutation of the colors at the new question pair $(\alpha(x),\beta(y))$. The two sides induce the same permutation $\phi_{x,y}$ because all equalities must be preserved.

Hold $x$ fixed. Compare the colors of the \emph{same} Alice answer at $y$ and $y'$. If $y,y'$ differ in $d$ coordinates there are $8\cdot2^d$ possible ordered color pairs. In each changed coordinate any two bits of the word can be specified freely, and elsewhere the two bits must agree. The answer bijection at $x$ is common to the two comparisons. Hence $\beta$ preserves Hamming distance. Using Bob's odd words in the same way proves this for $\alpha$.

If $y,y'$ differ only in coordinate $i$, their images differ in some coordinate $j$. With the second color fixed, the two possible first colors differ precisely in bit $i$. Their images under $\phi_{x,y}$ differ precisely in bit $j$. As the second color varies, this accounts for every edge of the binary cube in direction $i$. In particular, the image direction is independent of which neighbor $y'$ was used.

Varying $y_i$ determines the image direction from $\beta$ and $y$, independently of $x$. Varying $x_i$ determines it from $\alpha$ and $x$, independently of $y$. They must agree at every $(x,y)$ since both are determined by $\phi_{x,y}$. Thus the direction depends only on $i$. The three directions are distinct by injectivity on the neighbors of a color.

Undo this common copy permutation. Changing one question coordinate now changes only that coordinate in the image. Varying the other coordinates one at a time shows that each output label depends on its own input label alone. This gives six independent ternary permutations.

\subsection{Recovering the bits}
Undo these permutations along with the corresponding answer-position permutations. Each $\phi_{x,y}$ preserves all cube directions. Following edges from zero shows it is XOR by the vector $\phi_{x,y}(0)$. Its $i$th bit depends only on $(x,y_i)$ from Alice's side and only on $(x_i,y)$ from Bob's. On the full question product it therefore depends only on $(x_i,y_i)$. Varying the selected position recovers every bit of the answer.

Legality requires an even sum in every row and column of each matrix of changes. Its upper left two-by-two submatrix is free and determines the rest. Thus there are 16 shifts per copy. All the operations described preserve the game. Composing any exchange of roles with global player exchange and complementation reduces it to the fixed-role case. The full group has order
\[
 |\mathcal G|=2\cdot 6\cdot 6^6\cdot16^3=2{,}293{,}235{,}712.
\]

\newpage
\section{Verifying the classes}\label{sec:orbits}

To prove completeness we now count in the opposite direction. A list of inequivalent optimal pairs gives a lower bound on the number of labeled optima once we know each orbit size. We will match the upper bound of Section~\ref{sec:labeled}.

\subsection{Finding representatives}
Starting with an unseen normalized pair, \file{classify.cpp} tries both role orders and every copy order. For a nonconstant copy it tries all row orders moving the varying row to zero. In a constant copy it tries every row order. It applies the unique shift clearing rows 1 and 2, then all column orders sorting the masks, including ties. Here we need all symmetries, whereas the encoding in Section~\ref{sec:labeled} needed only one reversible choice.

These operations give exactly the normalized images, since moving a shift past a permutation merely permutes its entries. The program checks that the sets of images obtained from successive representatives are disjoint and exhaust the normalized list. In each class it also checks that the number of transformations fixing the representative times the sum of the record bounds over the normalized images equals $|\mathcal G|$.

\subsection{Checking representatives from the answers alone}
Write $\Delta_i(x,y)=A_i(x)_{y_i}\xor B_i(y)_{x_i}$. If two pairs have identical disagreement arrays, there is a unique shift in each copy taking one to the other, by the fixed-cell argument in Lemma~\ref{lem:unique}. Thus each question permutation and role order matching the arrays lifts to exactly one group element matching the tables.

For a proposed copy and role order, \file{orbits.py} forms a list for each of the six input axes. For each of its three labels it records the three individual disagreement totals in copy order and the number of joint wins, restricted to that label. Compare the six concatenated lists lexicographically, followed by the entire disagreement array in the same coordinate order.

Permuting one axis only reorders its own list, since the other lists sum over that axis. A minimum therefore sorts every list. The program tries \emph{all} permutations within ties and minimizes over copy and role orders. Two minimum keys agree precisely for pairs in the same orbit. The number of ways to reach the minimum equals the stabilizer order, since the transformations taking a pair to one fixed image form a coset. Minimizing separately for the two role orders gives the possible fixed-role keys.

\hd{Finite check 5}
All 513 representatives are legal and score 528. Their minimum keys are distinct. There are 1,024 distinct fixed-role keys. The full stabilizers have the following orders.
\begin{RDTable}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{lrrrrrrr}
\RDTableHead
Stabilizer order & 4 & 8 & 12 & 16 & 24 & 48 & 192\\
\hline
Number of classes & 312 & 161 & 1 & 31 & 3 & 4 & 1\\
\hline
\end{tabular}
\end{RDTable}
Summing $|\mathcal G|$ divided by each stabilizer order gives $230{,}147{,}702{,}784$ pairs in disjoint orbits. This attains the upper bound. Any further orbit would exceed it, proving Theorem~\ref{thm:count}.\hfill$\square$

\subsection{How the optima differ}
The number of copies constant for both players is invariant. Exactly one class has such a copy, so it contains the product in Section~1. In the first listed pair, for example, only copy 2 is constant for Alice and exactly copies 0 and 1 are constant for Bob.

In 502 classes each copy has 81 disagreements. In the others two copies have 81 and the third has 83, 85 or 87, in two, four and five classes respectively. Requiring each game separately to minimize disagreements would lose all eleven classes.

\newpage
\section{The Lean proof of the value}\label{sec:lean}

The formal proof establishes Theorem~\ref{thm:value} directly from the rules. It shares the rectangle argument and normalization with Sections~\ref{sec:rect}--\ref{sec:search}. For the final bound it replaces the scan of all triples by a test on a directed graph. No assertion about the output of a C++ program is a hypothesis of the theorem.

\subsection{Which game is formalized?}
All declarations below are in the namespace \file{MS}. A question in \file{Base.lean} is a function from the copy indices to $D$. Each entry of a \file{Table} with parameters $3,p$ has inputs consisting of a whole local triple and a copy index. Its output is a word $D\to\{\mathrm{false},\mathrm{true}\}$. The legality field requires the number of true bits modulo two to equal $p$, with $p=0$ for Alice and $p=1$ for Bob. Any legal table in Section~1 supplies such a function and conversely.

The predicate \file{Won} compares Alice's bit at $y_i$ with Bob's at $x_i$ for every $i$. The function \file{score} sums this indicator over all pairs. The lemmas \file{score\_card} and \file{board\_card} identify the winning count and the board size $9^3$. An equivalent encoding uses the sets of one positions, with equality of scores proved in \file{Fidelity.lean}.

For $A,B$ ranging over all legal tables, \file{MS.exact\_three} in \file{Value.lean} proves
\[
  \bigl(\exists A,B,\ W(A,B)=528\bigr)
  \ \land\ \bigl(\forall A,B,\ W(A,B)\le528\bigr).
\]
The witness in \file{Example.lean} is the construction of Section~1. The theorem \file{uniform\_three} divides by the number of question pairs over the rationals.

The theorem \file{MS.arbitrary\_randomness} in \file{Tapes.lean} treats a joint random tape on any nonempty space. One map from tapes to pairs of tables and one law apply to all questions. The law takes values in a linearly ordered field. It assigns mass zero and one to the empty and full sets, assigns nonnegative mass to each table-pair event and is additive when adjoining such an event to a disjoint finite union of them. These assumptions suffice because only finitely many pairs of tables can be selected. The proof sums their masses and averages the deterministic bound. A constant choice of tables attains it. Correlation between the players' tapes is allowed.

\subsection{Why three partitions need three directed edges}
The theorem \file{slice\_check} yields the row condition under a putative improvement. The proof uses the two-rectangle bound on the actual supports. If the relaxed count reaches 529 but the row condition fails, the relaxed count equals 529 and the support bound is at most 527. The theorem \file{map\_complete} then bounds the normalized maps against an unrestricted Bob.

Order the two other coordinates cyclically, transposing the middle map relative to Section~\ref{sec:search}. Write $F$ and $K$ in these coordinates. For two partitions set
\[
 \Phi(P,R)=\sum_{a\in P,\, b\in R} K(a,b)
           =\sum_{a\in P,\, b\in R}\max_T\sum_{c\in T}F(a,b,c).
\]
As in Section~\ref{sec:search}, allowing a separate $T$ for each pair $a,b$ bounds the score from above. Cyclic rotation preserves the score. A triple scoring at least 529 therefore requires
\[
 \Phi(P_0,P_1)\ge529,\qquad \Phi(P_1,P_2)\ge529,\qquad \Phi(P_2,P_0)\ge529 .
\]

\newpage
\subsection{Certifying coverage}
Call the partition $(0,0,511)$ in mask notation the \emph{pivot}. There are 3,280 other partitions. The formal statement \file{MS.Full.off\_pivot} guarantees that a specified list of 729 directed edges contains every ordered pair of nonpivot partitions with $\Phi\ge529$. A large projected score may come from incompatible third partitions. An edge by itself therefore gives no strategy beating 528.

Here is how to check coverage without considering every third partition. For every possible first mask $a<511$ and second mask $b\le511$ the certificates prove an upper bound $U(a,b)$ on $K(a,b)$. The full first mask would force a pivot. For a fixed nonpivot source $P$ put
\[
 B(m)=\sum_{a\in P}U(a,m).
\]
A destination $R$ with three parts, including any repetitions, has $\Phi(P,R)\le\sum_{m\in R} B(m)$. Assign a nonnegative integer price to each of the nine points and let $h(m)$ sum the prices on a mask. Every partition has total price $h(511)$. If $\Phi(P,R)\ge529$, at least one of its parts satisfies
\[
 3\bigl(B(m)+h(m)\bigr)\ \ge\ 529+h(511).
\]
Otherwise summing the three strict reverse inequalities gives a contradiction. The certificates either exclude every proper part or check the possible splits of its complement into the other two parts. The checks include ties and empty parts. The particular choice of prices affects the work required but cannot exclude a feasible destination.

The proof reuses an aggregate bound only after proving equality of the relevant sums. Consecutive intervals, 102 of length 32 and one of length 16, cover all 3,280 sources. The proof guide in the companion describes the local bounds and their packed integer representation.

\subsection{Closing the three cases}
With at least two pivots, \file{DoublePivot.lean} bounds the contribution of a part $a$ in the remaining partition by $194-6|a|$. Summation gives $3\cdot194-6\cdot9=528$. With one pivot, rotate it to the last position. The other two partitions would need a listed edge. The proof in \file{SinglePivot.lean} bounds the actual score with the pivot by 528 for every listed pair.

With no pivot, a strict improvement needs a closed walk of length three in the list. Every vertex on that walk has both an incoming and an outgoing edge. Among edges with both ends of this kind, \file{Core.lean} leaves only
\[
 2915\longrightarrow3275,\qquad 3266\longrightarrow3278,\qquad
 3279\longrightarrow3279
\]
in its indexing of the partitions. Only the loop can occur on the walk. Its partition has masks $(0,1,510)$, and the triple repeating it scores 512.

These cases discharge the last premise of the formal upper bound. The strict threshold allows the proof to discard ties at 528. It does not establish the classification in Theorem~\ref{thm:count}.

\newpage
\section{Reproducing the results}\label{sec:verify}

\subsection{The computation for both theorems}
The verification programs and the representative list are unchanged from \cite{old}. They are available in the companion to this version and in the \href{https://github.com/debussie/magic-square-three-copies/tree/70e5f4f8680a562b31f7168030e871b667b2923e}{original source repository at the v1.0 commit}. From the extracted companion directory, the command
\[
\file{python3 -B verification/replay.py run}
\]
creates a new directory named \file{run}. Use Python 3.9 or later with assertions enabled and a 64-bit Unix-like system with GCC or Clang, C++17, at least 32-bit \file{unsigned int} and the population-count builtin. The following checks use integer arithmetic.

\begin{RDTable}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{lll}
\RDTableHead
Program or option & Task & Expected result\\
\hline
\file{reduction.py} & Count matrices at 529 & 36,528 retained\\
\file{search.cpp} & All partition triples & 528 maximum\\
\file{crosscheck.cpp} & Maximizing list & 20,745 triples\\
\file{reduction.py --equality} & Include the 528 boundary & 26,496 joint exclusions\\
\file{boundary.py} & All 84 placements & 576 need paths in (9)\\
\file{classify.cpp} & Ties and normalized images & 199,542 pairs\\
\file{orbits.py} & Representatives alone & 513 distinct classes\\
\hline
\end{tabular}
\end{RDTable}

The largest search table takes $512^3$ bytes. Each $F$ is at most 27 and fits in a byte. The sum over the first two indices at a fixed third mask is at most 243 and the final score at most 729. Histograms and labeled totals use 64-bit counts. The companion specifies the encodings, file hashes and intermediate checks. The first two programs suffice for the finite steps of the value proof in Sections~1--\ref{sec:search}. Checking the representatives alone gives the lower count in Section~\ref{sec:orbits}, without the completeness argument.

\subsection{Formal verification of Theorem~\ref{thm:value}}
The companion's \file{lean/} directory includes a separate source archive, version 1.0.0-rc1, and the two verification records. Its guide gives the pinned dependencies and the commands to fetch them, build the project, audit the declarations and replay the proof. The formalization uses Lean 4.36.0-rc1. No result of the Python or C++ search is taken as an axiom.

Clean builds on macOS and in an Ubuntu Linux ARM64 guest compiled 392 project files. Both ran \file{leanchecker -v --fresh MagicSquare} and produced identical statement and axiom transcripts. The audit of 16,304 named declarations found only propositional extensionality, classical choice and quotient soundness. Replay checks the root and its imports in a fresh environment using the same kernel. It skips unsafe and partial constants. No project proof uses them.

Both runs used the same physical Apple M5 Pro and the same operator. The evidence tests portability across operating systems. Independent reproduction remains open. Trust still includes the interpretation of the formal game, Lean's foundations and kernel, the toolchain and dependency inputs, the operating system and the hardware.

\newpage
\subsection*{Contributions and limits of review}
Kenny Choi selected the problem, directed the investigation and takes responsibility for the results. Fable, Neon and Astra are working names for AI systems. Fable developed the adaptive-row approach, restricted two-game calculations and a layer search. Neon proposed the count matrices, complementary supports and the study of equality under symmetries, and analyzed the minimum-loss case. Fable's layer-search notebook identifies Claude. The exact model versions of Fable and Neon are unconfirmed.

Astra (OpenAI Codex, GPT-6) derived the transversal bound, combined the approaches, developed the classification, wrote and ran the verification programs and generated the representatives. Astra also developed and checked the Lean proof and certificates, conducted both platform runs, searched the literature and drafted and revised the manuscript.

A separate Codex GPT-6 reviewer knew the baseline and target. It identified a gap at equality and supplied the connected-component repair in Section~\ref{sec:joint}. It checked ties and representatives without repeating the full search. Both Codex sessions used the same model family and computer. Fable had seen the 529 threshold before checking the two computer-assisted proofs in an earlier draft and rerunning the programs. Neon knew the 528 construction and could not access the manuscript for review. Only Astra checked the formalization and the final revisions. The paper has not undergone formal peer review.

\smallskip
{\small \copyright\ 2026--2027 Kenny Choi \quad
\href{https://orcid.org/0009-0005-0184-8323}{ORCID 0009-0005-0184-8323}

Paper and LaTeX source under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Verification software and Lean sources under MIT.}
\end{document}